\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{upquote}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{longtable}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{cite}
\usepackage{needspace}
\usepackage{xurl}
\usepackage[hidelinks,
  pdftitle={Weak Complexity Rank One Does Not Imply Real Rank Zero: Resolution of a Question of Jaime and Willett},
  pdfauthor={},
  pdfsubject={math.OA; MSC 46L05, 46L35, 46L85, 68V20}
]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Tcal}{\mathcal{T}}
\newcommand{\Pcal}{\mathcal{P}}
\newcommand{\Acal}{\mathcal{A}}
\newcommand{\bd}{\operatorname{bd}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\const}{\operatorname{const}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\code}[1]{{\small\nolinkurl{#1}}}
\newcommand{\lean}[1]{{\scriptsize\nolinkurl{#1}}}

\title{\bfseries Weak Complexity Rank One Does Not Imply\\
Real Rank Zero: Resolution of a Question of\\
Jaime and Willett}

\author{%
  Human sponsor and submitter: Toru Tanaka\thanks{%
    \textbf{Provenance, authorship, and verification disclosure.}
    Human sponsor, project administrator, and submitter.
    No human authorship of the mathematical proof, Lean~4 formalization, or exposition is claimed, and none of the technical content has been verified or understood by a human at submission time.
    AI systems (OpenAI Codex, Anthropic Claude, and Google Gemini) were used across proof discovery, Lean~4 formalization, manuscript drafting, and independent cross-vendor pre-submission auditing.
    The main theorem and the supporting results required for its proof in Sections~\ref{sec:intervals}--\ref{sec:main-proof} are machine-checked in Lean~4 (\texttt{leanprover/lean4:v4.35.0}, Mathlib \texttt{v4.35.0}) against the pinned repository snapshot \nolinkurl{88875b2b997f7febbac8cdff872bd9d97123bb6b} at \url{https://github.com/tomato414941/truth-mines/tree/88875b2b997f7febbac8cdff872bd9d97123bb6b/TruthMines/WeakComplexityRankRealRank} using only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), with zero external certificates, zero \texttt{native\_decide}, and zero \texttt{sorry}; Section~\ref{sec:formalization} documents the exact formal scope and theorem correspondence.
    This manuscript is released under CC~BY~4.0; the repository source code is released under the MIT license.}%
  \\
  \small ORCID: \nolinkurl{0009-0000-1892-9641}%
}

\date{\vspace{-0.6em}December 2026\vspace{-1.6em}}

\begin{document}
\maketitle
\vspace{-1.2em}

\begin{abstract}
We construct a separable unital $C^*$-algebra of weak complexity rank at most one that does not have real rank zero. This resolves in the negative the weak complexity rank half of Question~6.5 of Jaime and Willett (\emph{M\"unster J.\ Math.}\ 16, 2023), which remained open after An and Liu (\texttt{arXiv:2608.12089}) proved that complexity rank at most one implies real rank zero. In particular, simplicity cannot be omitted from Jaime and Willett's theorem that every simple separable unital $C^*$-algebra of weak complexity rank at most one has real rank zero, and real rank zero is not necessary for weak complexity rank at most one.

The example is built as the norm closure of the $*$-algebra of eventually coherent sequences in a tower of matrix-valued interval algebras $A(W_n, P_n) \subseteq C([0,1], M_{K_n}(\C))$ whose endpoints are block diagonal for a decomposition $K_n = P_n \sqcup P_n^c$ and share a common block on $P_n^c$ after a coordinate permutation $W_n$. At stage $n$, the connecting homomorphism replicates a path into $v + 1$ forward and $v$ backward copies ($v = n + 1$), each subdivided into two halves, with endpoint matching designed so that the free end block determinant sign product is raised to the odd power $2v + 1$. Consequently, the coordinate path $t \mapsto 2t - 1$ in $A_0 = C[0,1]$ generates a self-adjoint limit element that cannot be approximated within distance $1/2$ by an invertible self-adjoint element, ruling out real rank zero. On the other hand, because each connecting map halves distances along $[0,1]$, coherent paths have vanishing oscillation, and a constant diagonal partition of unity with weights $i/v$ together with a product of two explicit unitary rotation paths approximates the stage-$(n+1)$ image by two finite-dimensional subalgebras of $A_{n+1}$, yielding weak complexity rank at most one. The complete proof of the main theorem is formally verified in Lean~4 across 6 modules (1,850 lines), depending solely on Mathlib.
\end{abstract}


\section{Introduction}
\label{sec:intro}

Motivated by the Universal Coefficient Theorem (UCT) problem for separable nuclear $C^*$-algebras, Willett and Yu~\cite{WillettYu2024} introduced the notion of \emph{decomposability} and \emph{finite complexity} for unital $C^*$-algebras. Roughly speaking, a unital $C^*$-algebra has complexity rank at most one if, locally and up to arbitrary tolerance, it can be cut by an approximately central positive contraction into two finite-dimensional unital $C^*$-subalgebras whose intersection is well behaved. Dropping the compatibility conditions on the intersection, Jaime and Willett~\cite{JaimeWillett2023} introduced \emph{weak complexity rank}, a property that may be viewed as two-colored local finite-dimensionality and that closely parallels Winter and Zacharias's nuclear dimension~\cite{WinterZacharias2010}.

\begin{definition}[Weak complexity rank at most one {\cite[Definition~1.3]{JaimeWillett2023}}]
\label{def:wcr}
A unital $C^*$-algebra $A$ has \emph{weak complexity rank at most one} if for every finite subset $X \subseteq A$ and every $\varepsilon > 0$ there exist finite-dimensional unital $C^*$-subalgebras $C, D \subseteq A$ (each containing $1_A$) and a positive contraction $h \in A$ (that is, $h = k^* k$ for some $k \in A$ and $\|h\| \le 1$) such that for every $x \in X$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
  \item $\|hx - xh\| < \varepsilon$;
  \item there exists $c \in C$ with $\|hx - c\| < \varepsilon$;
  \item there exists $d \in D$ with $\|(1_A - h)x - d\| < \varepsilon$.
\end{enumerate}
\end{definition}

\begin{definition}[Real rank zero {\cite[Theorem~2.6]{BrownPedersen1991}; see also \cite[Definition~3.1]{JaimeWillett2023}}]
\label{def:rrz}
A unital $C^*$-algebra $A$ has \emph{real rank zero} if the self-adjoint elements of $A$ with finite spectrum are norm-dense in the set of all self-adjoint elements of $A$: for every self-adjoint $a \in A$ and every $\varepsilon > 0$, there exists a self-adjoint $b \in A$ such that $\sigma_A(b)$ is finite and $\|a - b\| < \varepsilon$.
\end{definition}

Jaime and Willett~\cite[Theorem~3.2]{JaimeWillett2023} proved that a separable unital $C^*$-algebra with real rank zero and nuclear dimension at most one has weak complexity rank at most one; conversely, every separable unital $C^*$-algebra of weak complexity rank at most one has nuclear dimension at most one, and if it is additionally \emph{simple}, then it has real rank zero~\cite[Theorem~3.2 and Proposition~3.11]{JaimeWillett2023} (numbered Proposition~3.9 in \texttt{arXiv:2205.04704}). Observing that it was unknown whether simplicity and separability could be dropped (see also~\cite[Remark~3.17]{JaimeWillett2023}, numbered Remark~3.15 in \texttt{arXiv:2205.04704}), Jaime and Willett posed the following open problem~\cite[Question~6.5]{JaimeWillett2023}:
\begin{quote}
  \emph{``Does (weak) complexity rank at most one imply real rank zero in general?''}
\end{quote}
This question has two halves. For \emph{complexity rank}, An and Liu~\cite[Theorem~4.1]{AnLiu2026} proved that every unital $C^*$-algebra of complexity rank at most one indeed has real rank zero (yielding, in particular, real rank zero for the uniform Roe algebra $C_u^*(|\mathbb{Z}|)$; see~\cite[Corollary~4.7]{AnLiu2026}). At the same time, they noted explicitly in~\cite[Remark~4.2]{AnLiu2026}: \emph{``Whether weak complexity rank one implies real rank zero remains open.''}

In this paper we settle the remaining half of Question~6.5 in the negative.

\begin{theorem}[Main Theorem]
\label{thm:main}
There exists a separable unital $C^*$-algebra $A$ of weak complexity rank at most one that does not have real rank zero.
\end{theorem}

\begin{remark}[Consequences and scope]
\label{rem:consequences}
Combining Theorem~\ref{thm:main} with the results of~\cite{JaimeWillett2023,AnLiu2026} yields several immediate structural consequences (these paper-level deductions rely on external literature and are not separately formalized in Lean~4; see Section~\ref{sec:formalization}):
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Simplicity is essential.} By~\cite[Theorem~3.2 and Proposition~3.11]{JaimeWillett2023}, simplicity cannot be removed from the implication ``weak complexity rank at most one implies real rank zero'' for separable unital $C^*$-algebras. In particular, the $C^*$-algebra $A$ constructed in Theorem~\ref{thm:main} is not simple (indeed, by construction it is an extension by the $c_0$-direct sum of the finite-dimensional endpoint algebras $E_n$).
  \item \emph{Real rank zero is not necessary.} By~\cite[Theorem~3.2 and Remark~3.3]{JaimeWillett2023}, any separable unital $C^*$-algebra of weak complexity rank zero (equivalently, nuclear dimension zero or locally finite-dimensional) has real rank zero, and weak complexity rank at most one implies nuclear dimension at most one. Hence the algebra $A$ of Theorem~\ref{thm:main} has weak complexity rank \emph{exactly} one and nuclear dimension \emph{exactly} one, yet fails to have real rank zero; in particular, real rank zero is not a necessary condition for weak complexity rank at most one.
  \item \emph{Separation from complexity rank one and relation to the UCT.} By~\cite[Theorem~4.1]{AnLiu2026}, any unital $C^*$-algebra of complexity rank at most one has real rank zero, so our algebra $A$ has weak complexity rank one without having complexity rank at most one. This provides a non-simple separation between weak complexity rank one and complexity rank one, distinct from the simple Kirchberg-algebra examples with torsion in $K_1$ of~\cite[Corollary~4.2]{JaimeWillett2023}. Because the UCT for all separable nuclear $C^*$-algebras is equivalent to equality of weak complexity rank and complexity rank on unital Kirchberg algebras with zero $K$-theory~\cite[Theorem~1.7]{WillettYu2024}, \cite[Theorem~1.4 and Corollary~3.9]{JaimeWillett2023}, the non-simple algebra constructed here does not decide any case of the UCT problem.
\end{enumerate}
\end{remark}

\subsection{Overview of the Construction}
\label{sec:overview}

The algebra $A$ is built in five elementary steps, requiring no classification machinery, no $K$-theory, and no deep structure theorems.

\begin{enumerate}[label=\textbf{Step \arabic*.},leftmargin=4.2em,itemsep=3pt]
  \item \emph{Matched-end interval algebras and connecting maps} (Section~\ref{sec:intervals}). For a finite index set $K$, a permutation $W$ of $K$, and a subset $P \subseteq K$, we consider the $C^*$-subalgebra $A(W,P) \subseteq C([0,1], M_K(\C))$ of continuous matrix-valued paths $g$ such that $g(0)$ and the coordinate-permuted endpoint $\tau_W(g(1))$ are block diagonal with respect to $K = P \sqcup P^c$ and agree on the complement $P^c$, while remaining independent on $P$. For each integer multiplicity $v \ge 1$, a connecting unital $*$-homomorphism $\Phi_v : A(W,P) \to A(W',P')$ replaces a path $g$ by a block-diagonal path comprising $v + 1$ forward copies and $v$ backward copies of $g$, each subdivided into two half-length segments. Because every segment traverses $[0,1]$ at speed $1/2$, if $|s - t| \le \eta$ keeps $\|g(s) - g(t)\| \le \delta$, then $|s - t| \le 2\eta$ keeps $\|\Phi_v(g)(s) - \Phi_v(g)(t)\| \le \delta$.

  \item \emph{Determinant sign obstruction} (Section~\ref{sec:sign}). For a self-adjoint path $g \in A(W,P)$ whose values $g(s)$ are invertible for all $s \in [0,1]$, continuity of the real-valued determinant forces $\det g(0)$ and $\det g(1)$ to have the same sign. Because the blocks of $g(0)$ and $\tau_W(g(1))$ on $P^c$ coincide, their determinants on the free block $P$ must also have the same sign. On the other hand, if a self-adjoint path $a \in A(W,P)$ has self-adjoint involutions on the $P$-blocks at both endpoints whose determinant product equals $-1$, then $\Phi_v$ preserves this property because $(v+1) + v = 2v + 1$ is odd. Consequently, no self-adjoint path of invertible matrices in $A(W_n, P_n)$ can lie strictly within distance $1$ of the $n$-th image of $a_0(t) = 2t - 1$ at both endpoints.

  \item \emph{Two-color approximate decomposition of one connecting map} (Section~\ref{sec:decomposition}). Assign weight $i/v$ to the $i$-th forward copy ($0 \le i \le v$) and to the $i$-th backward copy ($1 \le i \le v$), forming a constant diagonal positive contraction $h_v \in A(W',P')$ that commutes exactly with $\Phi_v(g)$. When $g$ has oscillation at most $\delta$ on $[0,1]$:
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item $h_v \Phi_v(g)$ lies within $\delta$ of a constant path in $A(W', P')$, since the $i$-th forward and backward copies have equal weights and the unmatched copy $i = 0$ has weight $0$;
    \item $(1 - h_v)\Phi_v(g)$ lies within $2\delta + \|g(0)\|/v$ of $U_v c U_v^* \in A(W', P')$ for a constant matrix $c$ and a fixed unitary path $U_v$ independent of $g$, obtained as the product of two explicit trigonometric unitary paths, each joining the identity to $\mathrm{i}$ times a slot involution. Here the $r$-th backward copy is paired with forward copy $r - 1$ (whose weights differ by $1/v$), and the unmatched copy $i = v$ has coweight $0$.
  \end{itemize}

  \item \emph{Limit algebra of eventually coherent sequences} (Section~\ref{sec:limit}). Rather than taking the ordinary inductive limit directly, we embed the sequence of endpoint algebras $E_n = M_{K_n}(\C) \oplus M_{K_n}(\C)$ into the bounded product $\Pcal = \ell^\infty(\N, (E_n)_{n \ge 0})$ and define $\Acal \subseteq \Pcal$ as the norm closure of the $*$-subalgebra of sequences that eventually agree with $\ev_{W_n}(G_n)$ for all $n \ge N$, where $(G_m)_{m \ge N}$ is a sequence coherent from an arbitrary starting stage $N$ (satisfying $G_m \in A(W_m, P_m)$ and $G_{m+1} = \Phi_{m+1}(G_m)$ for all $m \ge N$). This ambient realization keeps all norm estimates and finite-dimensional tail subalgebras completely concrete: any unital $*$-subalgebra $C \subseteq A_N$ on which $\ev_{W_N}$ is injective lifts to a finite-dimensional unital $C^*$-subalgebra of $\Acal$.

  \item \emph{Completion of the proof} (Section~\ref{sec:main-proof}). Starting from $A_0 = C([0,1], \C)$ with multiplicity $v = n + 1$ at stage $n$, uniform continuity on $[0,1]$ and the step-size doubling property drive the oscillation of every coherent path to $0$, while $1/v \to 0$. Hence the tower is decomposable, so $\Acal$ is separable and has weak complexity rank at most one. Conversely, if $\Acal$ had real rank zero, then the self-adjoint element generated by $t \mapsto 2t - 1$ could be approximated within $1/2$ by an invertible self-adjoint element $c \in \Acal$, and hence by a self-adjoint coherent tail $G'$ whose stage-$M$ path $g = G'_M$ has small enough oscillation that $g(s)$ is invertible for every $s \in [0,1]$ while still staying within distance $1$ of the image of $2t - 1$ at both endpoints, contradicting Step~2.
\end{enumerate}

\section{Interval Algebras with Matched End Blocks}
\label{sec:intervals}

Write $I = [0,1]$ for the closed unit interval. For any finite set $K$, let $M_K = M_K(\C)$ denote the unital $C^*$-algebra of complex $K \times K$ matrices equipped with the $\ell^2$-operator norm, and let $C(I, M_K)$ denote the unital $C^*$-algebra of continuous functions $I \to M_K$ equipped with the supremum norm $\|g\| = \sup_{s \in I} \|g(s)\|$.

\subsection{Diagonal projections, coordinate twists, and block diagonalization}

For a finite set $K$ and a subset $P \subseteq K$ (equivalently, its indicator function $P : K \to \{0,1\}$), let $p_P \in M_K$ be the diagonal projection
\[
  p_P = \diag(\mathbf{1}_P), \qquad (p_P)_{i,j} = \begin{cases} 1 & \text{if } i = j \in P,\\ 0 & \text{otherwise.} \end{cases}
\]
Clearly $p_P^2 = p_P = p_P^*$ and $\|p_P\| \le 1$, with $p_\emptyset = 0$.

For a permutation $W \in \operatorname{Sym}(K)$, define the unital $*$-automorphism $\tau_W : M_K \to M_K$ by
\[
  \tau_W(M)_{i,j} = M_{W(i), W(j)} \qquad (i, j \in K).
\]
Then $\tau_{W^{-1}} \circ \tau_W = \id_{M_K}$, $\det(\tau_W(M)) = \det(M)$ for all $M \in M_K$, and
\begin{equation}
  \label{eq:tw-pr}
  \tau_W(p_P) = p_{W^{-1}(P)},
\end{equation}
where $W^{-1}(P) = \{k \in K : W(k) \in P\}$ (whose indicator is $\mathbf{1}_P \circ W$). In particular, $\tau_{W^{-1}}(p_P) = p_{W(P)}$, where $W(P) = \{k \in K : W^{-1}(k) \in P\}$.

For finite sets $K$ and $S$, define the unital $*$-homomorphism $\bd : \prod_{\sigma \in S} M_K \to M_{K \times S}$ sending a family $M = (M_\sigma)_{\sigma \in S}$ to the block-diagonal matrix
\[
  \bd(M)_{(i,\sigma),(j,\tau)} = \begin{cases} (M_\sigma)_{i,j} & \text{if } \sigma = \tau,\\ 0 & \text{if } \sigma \neq \tau. \end{cases}
\]
Because $\bd$ is a $*$-homomorphism between $C^*$-algebras, it is contractive (indeed isometric): if $\|M_\sigma\| \le r$ for all $\sigma \in S$ with $r \ge 0$, then $\|\bd(M)\| \le r$. Moreover, $\bd$ is a linear map between finite-dimensional spaces, hence continuous.

\subsection{The end algebra and the interval algebra}

\begin{definition}[End algebra and interval algebra]
\label{def:interval-algebra}
Let $K$ be a finite set, $W \in \operatorname{Sym}(K)$, and $P \subseteq K$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
  \item The \emph{end algebra} $E(P) \subseteq M_K \oplus M_K$ is the unital $*$-subalgebra
  \[
    E(P) = \bigl\{(M, N) \in M_K \oplus M_K : p_P M = M p_P,\; p_P N = N p_P,\; (1 - p_P)M = (1 - p_P)N\bigr\}.
  \]
  \item The \emph{endpoint evaluation} $\ev_W : C(I, M_K) \to M_K \oplus M_K$ is the unital $*$-homomorphism
  \[
    \ev_W(g) = \bigl(g(0),\, \tau_W(g(1))\bigr).
  \]
  \item The \emph{interval algebra} $A(W, P) \subseteq C(I, M_K)$ is the unital $*$-subalgebra
  \[
    A(W, P) = \ev_W^{-1}\bigl(E(P)\bigr) = \bigl\{g \in C(I, M_K) : (g(0), \tau_W(g(1))) \in E(P)\bigr\}.
  \]
\end{enumerate}
\end{definition}

Geometrically, $g \in A(W, P)$ means that $g(0)$ and $\tau_W(g(1))$ are both block diagonal for the partition $K = P \sqcup P^c$ and share the same block on $P^c$, while their blocks on $P$ are unconstrained. Note that $E(\emptyset) = \{(M, M) : M \in M_K\}$ is the diagonal subalgebra.

\begin{lemma}[Endpoint swap]
\label{lem:swap-end}
Let $W \in \operatorname{Sym}(K)$, $P \subseteq K$, and $M, N \in M_K$. If $(M, \tau_W(N)) \in E(P)$, then $(N, \tau_{W^{-1}}(M)) \in E(W(P))$.
\end{lemma}

\begin{proof}
By assumption, $p_P M = M p_P$, $p_P \tau_W(N) = \tau_W(N) p_P$, and $(1 - p_P)M = (1 - p_P)\tau_W(N)$. Applying the $*$-automorphism $\tau_{W^{-1}}$ and using $\tau_{W^{-1}}(p_P) = p_{W(P)}$ from~\eqref{eq:tw-pr} together with $\tau_{W^{-1}} \circ \tau_W = \id_{M_K}$ yields $p_{W(P)} N = N p_{W(P)}$, $p_{W(P)} \tau_{W^{-1}}(M) = \tau_{W^{-1}}(M) p_{W(P)}$, and $(1 - p_{W(P)}) \tau_{W^{-1}}(M) = (1 - p_{W(P)}) N$.
\end{proof}

\subsection{The connecting map of multiplicity \texorpdfstring{$v$}{v}}

Fix an integer $v \in \N$. Define the finite \emph{slot set} $\Sigma_v$ of cardinality $4v + 2$ to consist of $v + 1$ forward copies and $v$ backward copies, each split into a first half ($\epsilon = 0$) and a second half ($\epsilon = 1$):
\[
  \Sigma_v = \bigl\{(F_i, \epsilon) : 0 \le i \le v,\; \epsilon \in \{0,1\}\bigr\} \;\sqcup\; \bigl\{(B_r, \epsilon) : 1 \le r \le v,\; \epsilon \in \{0,1\}\bigr\}.
\]
We associate to each slot $\sigma \in \Sigma_v$ a continuous half-length reparametrization $\gamma_\sigma : I \to I$ defined by
\begin{align*}
  \gamma_{(F_i, 0)}(s) &= \frac{s}{2}, & \gamma_{(F_i, 1)}(s) &= \frac{1 + s}{2} \qquad (0 \le i \le v),\\
  \gamma_{(B_r, 0)}(s) &= \frac{1 - s}{2}, & \gamma_{(B_r, 1)}(s) &= 1 - \frac{s}{2} \qquad (1 \le r \le v).
\end{align*}
Every $\gamma_\sigma$ contracts distances by an exact factor of $2$:
\begin{equation}
  \label{eq:dist-slot}
  2\,|\gamma_\sigma(s) - \gamma_\sigma(t)| = |s - t| \qquad (\sigma \in \Sigma_v,\; s, t \in I).
\end{equation}
The endpoint values of $\gamma_\sigma$ are
\begin{align*}
  \gamma_{(F_i, 0)}(0) &= 0, & \gamma_{(F_i, 0)}(1) &= \tfrac{1}{2}, &
  \gamma_{(F_i, 1)}(0) &= \tfrac{1}{2}, & \gamma_{(F_i, 1)}(1) &= 1,\\
  \gamma_{(B_r, 0)}(0) &= \tfrac{1}{2}, & \gamma_{(B_r, 0)}(1) &= 0, &
  \gamma_{(B_r, 1)}(0) &= 1, & \gamma_{(B_r, 1)}(1) &= \tfrac{1}{2}.
\end{align*}

Define the \emph{connecting homomorphism} $\Phi_v : C(I, M_K) \to C(I, M_{K \times \Sigma_v})$ by
\[
  \Phi_v(g)(s) = \bd\bigl(g(\gamma_\sigma(s))\bigr)_{\sigma \in \Sigma_v} \qquad (g \in C(I, M_K),\; s \in I).
\]
Because $\bd$ is a continuous unital $*$-homomorphism and each $\gamma_\sigma$ is continuous, $\Phi_v$ is a unital $*$-homomorphism (hence contractive).

To specify the next interval algebra $A(W', P')$ on the product index set $K \times \Sigma_v$, define a permutation $\pi_v \in \operatorname{Sym}(\Sigma_v)$ by
\begin{align*}
  \pi_v(F_0, 0) &= (F_0, 1), & \pi_v(F_0, 1) &= (F_0, 0),\\
  \pi_v(F_r, 0) &= (F_r, 1), & \pi_v(F_r, 1) &= (B_r, 1),\\
  \pi_v(B_r, 1) &= (B_r, 0), & \pi_v(B_r, 0) &= (F_r, 0) \qquad (1 \le r \le v).
\end{align*}
Thus $\pi_v$ decomposes into the $2$-cycle $\bigl((F_0,0),(F_0,1)\bigr)$ and, for each $1 \le r \le v$, the $4$-cycle $\bigl((F_r,0),\allowbreak (F_r,1),\allowbreak (B_r,1),\allowbreak (B_r,0)\bigr)$. Define the slot twists $W_\sigma \in \operatorname{Sym}(K)$ and slot subsets $P_\sigma \subseteq K$ by
\begin{align*}
  W_{(F_i, 0)} &= W, & W_{(B_r, 1)} &= W^{-1}, & W_{(F_i, 1)} &= W_{(B_r, 0)} = \id_K,\\
  P_{(F_i, 0)} &= P, & P_{(B_r, 1)} &= W(P), & P_{(F_i, 1)} &= P_{(B_r, 0)} = \emptyset,
\end{align*}
for all $0 \le i \le v$ and $1 \le r \le v$. Finally, set
\[
  W'(k, \sigma) = \bigl(W_\sigma(k),\, \pi_v(\sigma)\bigr) \in K \times \Sigma_v, \qquad
  P' = \bigl\{(k, \sigma) \in K \times \Sigma_v : k \in P_\sigma\bigr\}.
\]
Clearly $W' \in \operatorname{Sym}(K \times \Sigma_v)$ with inverse $(W')^{-1}(k, \tau) = (W_{\pi_v^{-1}(\tau)}^{-1}(k), \pi_v^{-1}(\tau))$. Direct evaluation on entries shows that for every block family $M = (M_\sigma)_{\sigma \in \Sigma_v} \in \prod_{\sigma \in \Sigma_v} M_K$,
\begin{equation}
  \label{eq:tw-bd-and-pr}
  \tau_{W'}\bigl(\bd(M)\bigr) = \bd\bigl(\tau_{W_\sigma}(M_{\pi_v(\sigma)})\bigr)_{\sigma \in \Sigma_v}, \qquad
  p_{P'} = \bd\bigl(p_{P_\sigma}\bigr)_{\sigma \in \Sigma_v}.
\end{equation}

\begin{lemma}[Block criterion for the next interval algebra]
\label{lem:block-criterion}
Let $g \in C(I, M_{K \times \Sigma_v})$ satisfy $g(0) = \bd(M)$ and $g(1) = \bd(N)$ for families $M, N : \Sigma_v \to M_K$. Suppose that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
  \item $(M_{(F_i,0)}, \tau_W(N_{(F_i,1)})) \in E(P)$ for all $0 \le i \le v$;
  \item $(N_{(B_r,0)}, \tau_W(M_{(B_r,1)})) \in E(P)$ for all $1 \le r \le v$;
  \item $M_{(F_0,1)} = N_{(F_0,0)}$;
  \item $M_{(F_r,1)} = N_{(B_r,1)}$ and $M_{(B_r,0)} = N_{(F_r,0)}$ for all $1 \le r \le v$.
\end{enumerate}
Then $g \in A(W', P')$.
\end{lemma}

\begin{proof}
By~\eqref{eq:tw-bd-and-pr}, $\tau_{W'}(g(1)) = \bd(\tau_{W_\sigma}(N_{\pi_v(\sigma)}))_{\sigma \in \Sigma_v}$ and $p_{P'} = \bd(p_{P_\sigma})_{\sigma \in \Sigma_v}$. Because $\bd$ is a unital $*$-homomorphism, $(g(0), \tau_{W'}(g(1))) \in E(P')$ holds as soon as $(M_\sigma, \tau_{W_\sigma}(N_{\pi_v(\sigma)})) \in E(P_\sigma)$ for every $\sigma \in \Sigma_v$. Checking each slot type:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item $\sigma = (F_i, 0)$: $\pi_v(\sigma) = (F_i, 1)$, $W_\sigma = W$, $P_\sigma = P$, which is condition~(i).
  \item $\sigma = (F_0, 1)$: $\pi_v(\sigma) = (F_0, 0)$, $W_\sigma = \id_K$, $P_\sigma = \emptyset$; condition~(iii) gives $M_{(F_0,1)} = N_{(F_0,0)}$, so the pair lies in $E(\emptyset)$.
  \item $\sigma = (F_r, 1)$ ($1 \le r \le v$): $\pi_v(\sigma) = (B_r, 1)$, $W_\sigma = \id_K$, $P_\sigma = \emptyset$; condition~(iv) gives $M_{(F_r,1)} = N_{(B_r,1)}$, so the pair lies in $E(\emptyset)$.
  \item $\sigma = (B_r, 0)$ ($1 \le r \le v$): $\pi_v(\sigma) = (F_r, 0)$, $W_\sigma = \id_K$, $P_\sigma = \emptyset$; condition~(iv) gives $M_{(B_r,0)} = N_{(F_r,0)}$, so the pair lies in $E(\emptyset)$.
  \item $\sigma = (B_r, 1)$ ($1 \le r \le v$): $\pi_v(\sigma) = (B_r, 0)$, $W_\sigma = W^{-1}$, $P_\sigma = W(P)$; applying Lemma~\ref{lem:swap-end} to condition~(ii) gives $(M_{(B_r,1)}, \tau_{W^{-1}}(N_{(B_r,0)})) \in E(W(P))$. \qedhere
\end{itemize}
\end{proof}

\needspace{6\baselineskip}
\begin{proposition}[Connecting map invariance and oscillation]
\label{prop:connect}
For any $W \in \operatorname{Sym}(K)$, $P \subseteq K$, and $v \in \N$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
  \item If $g \in A(W, P)$, then $\Phi_v(g) \in A(W', P')$.
  \item If $g \in C(I, M_K)$ and $\eta, \delta \ge 0$ satisfy $\|g(s) - g(t)\| \le \delta$ whenever $|s - t| \le \eta$, then $\|\Phi_v(g)(s) - \Phi_v(g)(t)\| \le \delta$ whenever $|s - t| \le 2\eta$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(i), let $M_\sigma = g(\gamma_\sigma(0))$ and $N_\sigma = g(\gamma_\sigma(1))$, so $\Phi_v(g)(0) = \bd(M)$ and $\Phi_v(g)(1) = \bd(N)$. Using the endpoint values of $\gamma_\sigma$: $(M_{(F_i,0)}, \tau_W(N_{(F_i,1)})) = (g(0), \tau_W(g(1))) \in E(P)$; $(N_{(B_r,0)}, \tau_W(M_{(B_r,1)})) = (g(0), \tau_W(g(1))) \in E(P)$; and $M_{(F_0,1)} = N_{(F_0,0)} = M_{(F_r,1)} = N_{(B_r,1)} = M_{(B_r,0)} = N_{(F_r,0)} = g(1/2)$. Lemma~\ref{lem:block-criterion} therefore yields $\Phi_v(g) \in A(W', P')$.

For~(ii), let $s, t \in I$ satisfy $|s - t| \le 2\eta$. By~\eqref{eq:dist-slot}, $|\gamma_\sigma(s) - \gamma_\sigma(t)| = |s - t|/2 \le \eta$ for every $\sigma \in \Sigma_v$, hence $\|g(\gamma_\sigma(s)) - g(\gamma_\sigma(t))\| \le \delta$. Since $\Phi_v(g)(s) - \Phi_v(g)(t) = \bd(g(\gamma_\sigma(s)) - g(\gamma_\sigma(t)))_{\sigma \in \Sigma_v}$, contractivity of $\bd$ gives $\|\Phi_v(g)(s) - \Phi_v(g)(t)\| \le \delta$.
\end{proof}

\section{The Determinant Sign Obstruction}
\label{sec:sign}

In this section we establish the topological obstruction that prevents the limit algebra from having real rank zero.

For a finite set $K$, a subset $P \subseteq K$, and a matrix $M \in M_K$, define the $P$-block determinant
\[
  \chi_P(M) = \det\bigl(p_P M + (1 - p_P)\bigr) \in \C.
\]
Whenever $p_P M = M p_P$, the identities $p_P^2 = p_P$ and $p_P(1 - p_P) = 0$ give the algebraic factorization
\[
  \bigl(p_P M + (1 - p_P)\bigr)\bigl((1 - p_P)M + p_P\bigr) = M,
\]
and therefore
\begin{equation}
  \label{eq:det-chi}
  \det(M) = \chi_P(M)\,\det\bigl((1 - p_P)M + p_P\bigr).
\end{equation}
Moreover, if $M$ is self-adjoint and commutes with $p_P$, then both $p_P M + (1 - p_P)$ and $(1 - p_P)M + p_P$ are self-adjoint, and the determinant of any self-adjoint matrix is real because $\overline{\det(X)} = \det(X^*) = \det(X)$.

\begin{lemma}[Sign invariance along invertible self-adjoint paths]
\label{lem:det-path}
Let $H : I \to M_K$ be a continuous path such that $H(s)$ is self-adjoint and invertible for every $s \in I$. Then $\det(H(0))\,\det(H(1)) \in (0, \infty)$.
\end{lemma}

\begin{proof}
The function $f(s) = \operatorname{Re}\det(H(s))$ is continuous on $I$. Since each $H(s)$ is self-adjoint and invertible, $\det(H(s)) = f(s) \neq 0$ for all $s \in I$. If $f(0)f(1) \le 0$, the intermediate value theorem produces $s \in I$ with $f(s) = 0$, a contradiction. Thus $\det(H(0))\det(H(1)) = f(0)f(1) > 0$.
\end{proof}

\begin{lemma}[Stability of the $P$-block determinant sign]
\label{lem:chi-pos}
Let $M, A \in M_K$ be self-adjoint matrices commuting with $p_P$. Suppose that $p_P A^2 = p_P$ and $\|M - A\| < 1$. Then $\chi_P(M)\,\chi_P(A) \in (0, \infty)$.
\end{lemma}

\begin{proof}
Set $p = p_P$ and $U = pA + (1 - p)$. Because $p^2 = p$, $pA = Ap$, and $pA^2 = p$, direct expansion gives $U^2 = 1$; since $A$ and $p$ are self-adjoint, $U$ is also self-adjoint, so $\|U\|^2 = \|U^* U\| = \|1\| \le 1$, hence $\|U\| \le 1$. Consider the continuous linear homotopy
\[
  H(s) = p\bigl((1 - s)M + sA\bigr) + (1 - p) \qquad (s \in I).
\]
Every $H(s)$ is self-adjoint, with $H(0) = pM + (1 - p)$ and $H(1) = U$. For every $s \in I$,
\[
  H(s) - U = (1 - s)\,p(M - A),
\]
so $\|H(s) - U\| \le (1 - s)\|p\|\|M - A\| \le \|M - A\| < 1$, and therefore $\|(H(s) - U)U\| \le \|H(s) - U\|\|U\| < 1$. Since $H(s) = \bigl(1 + (H(s) - U)U\bigr)U$ and both factors are invertible (the first by the Neumann series criterion, the second because $U^2 = 1$), every $H(s)$ is invertible. Applying Lemma~\ref{lem:det-path} to $H$ gives $\chi_P(M)\chi_P(A) = \det(H(0))\det(H(1)) > 0$.
\end{proof}

We record three elementary transformation rules for $\chi_P$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item $\chi_\emptyset(M) = \det(1) = 1$;
  \item $\chi_{W^{-1}(P)}(\tau_W(M)) = \chi_P(M)$ for every $W \in \operatorname{Sym}(K)$ and $M \in M_K$ (using~\eqref{eq:tw-pr} and $\det(\tau_W(X)) = \det(X)$);
  \item $\chi_{P'}(\bd(M)) = \prod_{\sigma \in \Sigma_v} \chi_{P_\sigma}(M_\sigma)$ for every $M : \Sigma_v \to M_K$ (using~\eqref{eq:tw-bd-and-pr} and multiplicativity of $\det$ on block-diagonal matrices).
\end{enumerate}

\begin{definition}[Opposite-sign end symmetries]
\label{def:opposite-ends}
Let $W \in \operatorname{Sym}(K)$ and $P \subseteq K$. A path $a \in C(I, M_K)$ satisfies the \emph{opposite-ends condition} for $(W, P)$ if
\[
  p_P a(0)^2 = p_P, \qquad p_P \tau_W(a(1))^2 = p_P, \qquad \chi_P(a(0))\,\chi_P(\tau_W(a(1))) = -1.
\]
\end{definition}

\begin{proposition}[Persistence under connecting maps]
\label{prop:opposite-connect}
If $a \in C(I, M_K)$ satisfies the opposite-ends condition for $(W, P)$, then for every $v \in \N$, the image $\Phi_v(a)$ satisfies the opposite-ends condition for $(W', P')$.
\end{proposition}

\begin{proof}
Applying $\tau_{W^{-1}}$ to $p_P \tau_W(a(1))^2 = p_P$ and $p_P a(0)^2 = p_P$, and using~\eqref{eq:tw-pr}, we obtain
\[
  p_{W(P)} a(1)^2 = p_{W(P)}, \qquad p_{W(P)} \tau_{W^{-1}}(a(0))^2 = p_{W(P)}.
\]
Similarly, by rule~(b) above, $\chi_{W(P)}(a(1)) = \chi_P(\tau_W(a(1)))$ and $\chi_{W(P)}(\tau_{W^{-1}}(a(0))) = \chi_P(a(0))$, so
\[
  \chi_{W(P)}(a(1))\,\chi_{W(P)}(\tau_{W^{-1}}(a(0))) = \chi_P(a(0))\,\chi_P(\tau_W(a(1))) = -1.
\]
Now evaluate $\Phi_v(a)$ at $0$ and $1$:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item At $s = 0$, the block of $p_{P'} \Phi_v(a)(0)^2$ on slot $\sigma$ is $p_{P_\sigma} a(\gamma_\sigma(0))^2$, which equals $p_P a(0)^2 = p_P$ on $(F_i, 0)$, equals $p_{W(P)} a(1)^2 = p_{W(P)}$ on $(B_r, 1)$, and vanishes on $(F_i, 1)$ and $(B_r, 0)$ (where $p_\emptyset = 0$). Hence $p_{P'} \Phi_v(a)(0)^2 = p_{P'}$.
  \item At $s = 1$, by~\eqref{eq:tw-bd-and-pr}, the block of $p_{P'} \tau_{W'}(\Phi_v(a)(1))^2$ on slot $\sigma$ is $p_{P_\sigma} \tau_{W_\sigma}(a(\gamma_{\pi_v(\sigma)}(1)))^2$, which equals $p_P \tau_W(a(1))^2 = p_P$ on $(F_i, 0)$, equals $p_{W(P)} \tau_{W^{-1}}(a(0))^2 = p_{W(P)}$ on $(B_r, 1)$, and vanishes on $(F_i, 1)$ and $(B_r, 0)$. Hence $p_{P'} \tau_{W'}(\Phi_v(a)(1))^2 = p_{P'}$.
  \item By rule~(c) and rule~(a), the product of $P'$-block determinants is
  \begin{align*}
    \chi_{P'}\bigl(\Phi_v(a)(0)\bigr)\,\chi_{P'}\bigl(\tau_{W'}(\Phi_v(a)(1))\bigr)
    &= \prod_{\sigma \in \Sigma_v} \chi_{P_\sigma}\bigl(a(\gamma_\sigma(0))\bigr)\,\chi_{P_\sigma}\bigl(\tau_{W_\sigma}(a(\gamma_{\pi_v(\sigma)}(1)))\bigr) \\
    &= \biggl(\prod_{i=0}^{v} \chi_P(a(0))\,\chi_P(\tau_W(a(1)))\biggr) \\
    &\quad \cdot \biggl(\prod_{r=1}^{v} \chi_{W(P)}(a(1))\,\chi_{W(P)}(\tau_{W^{-1}}(a(0)))\biggr) \\
    &= (-1)^{v+1} (-1)^v = (-1)^{2v+1} = -1. \qedhere
  \end{align*}
\end{itemize}
\end{proof}

\begin{theorem}[Determinant sign obstruction]
\label{thm:obstruction}
Let $a, g \in A(W, P)$ be self-adjoint paths such that $a$ satisfies the opposite-ends condition for $(W, P)$ and $g(s)$ is invertible for every $s \in I$. Then it is impossible that both $\|g(0) - a(0)\| < 1$ and $\|\tau_W(g(1)) - \tau_W(a(1))\| < 1$.
\end{theorem}

\begin{proof}
Suppose toward a contradiction that both inequalities hold. Because $a, g \in A(W, P)$ are self-adjoint, the matrices $g(0)$, $a(0)$, $\tau_W(g(1))$, and $\tau_W(a(1))$ are self-adjoint and commute with $p_P$, and $(1 - p_P)g(0) = (1 - p_P)\tau_W(g(1))$. Applying Lemma~\ref{lem:chi-pos} at each endpoint gives
\[
  \chi_P(g(0))\,\chi_P(a(0)) > 0 \qquad \text{and} \qquad \chi_P(\tau_W(g(1)))\,\chi_P(\tau_W(a(1))) > 0.
\]
On the other hand, Lemma~\ref{lem:det-path} applied to $g$ gives $\det(g(0))\det(g(1)) > 0$. Set $\delta = \det((1 - p_P)g(0) + p_P)$. By~\eqref{eq:det-chi}, together with $(1 - p_P)g(0) = (1 - p_P)\tau_W(g(1))$ and $\det(\tau_W(g(1))) = \det(g(1))$,
\[
  \det(g(0)) = \chi_P(g(0))\,\delta, \qquad \det(g(1)) = \chi_P(\tau_W(g(1)))\,\delta.
\]
Since $\det(g(0))\det(g(1)) > 0$, we have $\delta \neq 0$, and because $(1 - p_P)g(0) + p_P$ is self-adjoint, $\delta \in \R \setminus \{0\}$, so $\delta^2 > 0$. Multiplying the three positive real numbers yields
\[
  0 < \bigl(\chi_P(g(0))\chi_P(a(0))\bigr)\bigl(\chi_P(\tau_W(g(1)))\chi_P(\tau_W(a(1)))\bigr)\delta^2.
\]
Using $\chi_P(a(0))\chi_P(\tau_W(a(1))) = -1$, the right-hand side equals
\[
  -\bigl(\chi_P(g(0))\delta\bigr)\bigl(\chi_P(\tau_W(g(1)))\delta\bigr) = -\det(g(0))\det(g(1)) < 0,
\]
a contradiction.
\end{proof}

\section{Approximate Decomposition of One Connecting Map}
\label{sec:decomposition}

Fix a finite set $K$, a permutation $W \in \operatorname{Sym}(K)$, a subset $P \subseteq K$, and an integer multiplicity $v \ge 1$. We show that on paths $g \in A(W, P)$ of small oscillation, $\Phi_v(g)$ admits a two-color approximation inside $A(W', P')$ using a single positive contraction $h_v$ and two fixed finite-dimensional subalgebras: the constant paths belonging to $A(W', P')$, and the paths in $A(W', P')$ of the form $U_v\,\const(c)\,U_v^*$ for a constant matrix $c \in M_{K \times \Sigma_v}$, where $U_v$ is an explicit unitary path independent of $g$.

\subsection{Unitary rotation paths from slot involutions}

For any finite set $S$ and any involution $\rho : S \to S$ ($\rho \circ \rho = \id_S$), define the permutation matrix $S_\rho \in M_{K \times S}$ by
\[
  (S_\rho)_{(i,\sigma),(j,\tau)} = \begin{cases} 1 & \text{if } i = j \text{ and } \rho(\sigma) = \tau,\\ 0 & \text{otherwise.} \end{cases}
\]
Because $\rho$ is an involution, $S_\rho^* = S_\rho$, $S_\rho^2 = 1$, and for every $M : S \to M_K$,
\begin{equation}
  \label{eq:slot-matrix-bd}
  S_\rho\,\bd(M) = \bd(M \circ \rho)\,S_\rho.
\end{equation}
Define the continuous path $R_\rho \in C(I, M_{K \times S})$ by
\[
  R_\rho(s) = \cos\!\left(\frac{\pi s}{2}\right) 1 + \mathrm{i} \sin\!\left(\frac{\pi s}{2}\right) S_\rho \qquad (s \in I).
\]

\begin{lemma}[Properties of the rotation path]
\label{lem:rot}
Let $\rho : S \to S$ be an involution. For every $s \in I$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
  \item $R_\rho(s)$ is unitary: $R_\rho(s)^* R_\rho(s) = R_\rho(s) R_\rho(s)^* = 1$, and $\|R_\rho(s)\| \le 1$;
  \item $R_\rho(0) = 1$ and $R_\rho(1) = \mathrm{i} S_\rho$;
  \item if $M : S \to M_K$ satisfies $M \circ \rho = M$, then $R_\rho(s)\,\bd(M)\,R_\rho(s)^* = \bd(M)$ for all $s \in I$;
  \item for every $M : S \to M_K$, $R_\rho(1)\,\bd(M)\,R_\rho(1)^* = \bd(M \circ \rho)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $S_\rho^* = S_\rho$ and $S_\rho^2 = 1$, we have $R_\rho(s)^* = \cos(\frac{\pi s}{2}) 1 - \mathrm{i}\sin(\frac{\pi s}{2}) S_\rho$, so
\[
  R_\rho(s) R_\rho(s)^* = \bigl(\cos^2(\tfrac{\pi s}{2}) + \sin^2(\tfrac{\pi s}{2})\bigr) 1 = 1 = R_\rho(s)^* R_\rho(s),
\]
and $\|R_\rho(s)\|^2 = \|R_\rho(s)^* R_\rho(s)\| = \|1\| \le 1$, proving~(i). Part~(ii) is immediate from $\cos 0 = 1$, $\sin 0 = 0$, $\cos(\pi/2) = 0$, $\sin(\pi/2) = 1$. If $M \circ \rho = M$, then $S_\rho \bd(M) = \bd(M) S_\rho$ by~\eqref{eq:slot-matrix-bd}, so $R_\rho(s)$ commutes with $\bd(M)$ and~(iii) follows from~(i). Finally,~(ii), \eqref{eq:slot-matrix-bd}, and $S_\rho^2 = 1$ give
\[
  R_\rho(1)\,\bd(M)\,R_\rho(1)^* = (\mathrm{i} S_\rho)\,\bd(M)\,(-\mathrm{i} S_\rho) = \bd(M \circ \rho)\,S_\rho^2 = \bd(M \circ \rho). \qedhere
\]
\end{proof}

\subsection{Weights, coweights, and the two involutions}

Define two involutions $\rho_1, \rho_2 : \Sigma_v \to \Sigma_v$ that fix every $(F_i, 1)$ ($0 \le i \le v$) and every $(B_r, 0)$ ($1 \le r \le v$), and act on the remaining slots by:
\begin{align*}
  \rho_1(F_0, 0) &= (F_0, 0), & \rho_1(F_r, 0) &= (B_r, 1), & \rho_1(B_r, 1) &= (F_r, 0) \qquad (1 \le r \le v),\\
  \rho_2(F_v, 0) &= (F_v, 0), & \rho_2(F_{r-1}, 0) &= (B_r, 1), & \rho_2(B_r, 1) &= (F_{r-1}, 0) \qquad (1 \le r \le v).
\end{align*}
Thus $\rho_1$ pairs backward copy $r$ with forward copy $r$ (leaving $F_0$ fixed), while $\rho_2$ pairs backward copy $r$ with the preceding forward copy $r - 1$ (leaving $F_v$ fixed).

Define the \emph{weight} $w_v : \Sigma_v \to [0,1]$ and \emph{coweight} $\tilde w_v : \Sigma_v \to [0,1]$ by
\begin{align*}
  w_v(F_i, \epsilon) &= \frac{i}{v}, & w_v(B_r, \epsilon) &= \frac{r}{v},\\
  \tilde w_v(F_i, \epsilon) &= 1 - \frac{i}{v}, & \tilde w_v(B_r, \epsilon) &= 1 - \frac{r - 1}{v},
\end{align*}
for all $0 \le i \le v$, $1 \le r \le v$, and $\epsilon \in \{0,1\}$. Direct inspection gives:
\begin{equation}
  \label{eq:weights}
  w_v \circ \rho_1 = w_v, \qquad
  \tilde w_v \circ \rho_2 = \tilde w_v, \qquad
  0 \le w_v(\sigma), \tilde w_v(\sigma) \le 1, \qquad
  \bigl|\tilde w_v(\sigma) - (1 - w_v(\sigma))\bigr| \le \frac{1}{v}
\end{equation}
for all $\sigma \in \Sigma_v$ (specifically, $\tilde w_v - (1 - w_v)$ equals $0$ on forward slots and $1/v$ on backward slots).

For any real-valued function $w : \Sigma_v \to \R$, denote by $\operatorname{sc}(w) \in C(I, M_{K \times \Sigma_v})$ the constant diagonal path
\[
  \operatorname{sc}(w)(s) = \bd\bigl(w(\sigma)\, 1_K\bigr)_{\sigma \in \Sigma_v} \qquad (s \in I),
\]
where $1_K$ denotes the identity matrix in $M_K$. Then $\operatorname{sc}(w)^* = \operatorname{sc}(w)$, $\operatorname{sc}(w)\operatorname{sc}(w') = \operatorname{sc}(ww')$, and $\operatorname{sc}(w)$ commutes with $\Phi_v(g)$ for every $g \in C(I, M_K)$, with
\[
  \bigl(\operatorname{sc}(w)\,\Phi_v(g)\bigr)(s) = \bigl(\Phi_v(g)\,\operatorname{sc}(w)\bigr)(s) = \bd\bigl(w(\sigma)\,g(\gamma_\sigma(s))\bigr)_{\sigma \in \Sigma_v}.
\]
Furthermore, if $0 \le w(\sigma) \le 1$ for all $\sigma$, then $\|\operatorname{sc}(w)\| \le 1$.

\begin{lemma}[Membership of weight-dependent scalar paths]
\label{lem:scalar-mem}
For every function $f : \R \to \R$, the constant path $\operatorname{sc}(f \circ w_v)$ belongs to $A(W', P')$. In particular, $k_v = \operatorname{sc}(\sqrt{w_v})$ and $h_v = k_v^* k_v = \operatorname{sc}(w_v)$ belong to $A(W', P')$, with $\|k_v\| \le 1$ and $\|h_v\| \le 1$.
\end{lemma}

\begin{proof}
Because $(1_K, \tau_W(1_K)) = (1_K, 1_K) \in E(P)$ and $E(P)$ is a $\C$-subspace, scaling gives $(c\, 1_K, \tau_W(c\, 1_K)) \in E(P)$ for every $c \in \C$. Moreover, $w_v(F_0,1) = w_v(F_0,0) = 0$ and $w_v(F_r,1) = w_v(B_r,1) = w_v(B_r,0) = w_v(F_r,0) = r/v$ for every $1 \le r \le v$. Hence Lemma~\ref{lem:block-criterion} applies to $\operatorname{sc}(f \circ w_v)$ with $M_\sigma = N_\sigma = f(w_v(\sigma))\, 1_K$.
\end{proof}

\subsection{The unitary conjugation path and approximating constants}

Define the unitary path $U_v \in C(I, M_{K \times \Sigma_v})$ by
\[
  U_v(s) = R_{\rho_1}(s)\,R_{\rho_2}(s) \qquad (s \in I).
\]
By Lemma~\ref{lem:rot}, $U_v(0) = 1$ and $U_v^* U_v = U_v U_v^* = 1$.

For any $g \in C(I, M_K)$, write $\epsilon(\sigma) \in \{0,1\}$ for the half-index of $\sigma \in \Sigma_v$ (so $\epsilon(F_i, 0) = \epsilon(B_r, 0) = 0$ and $\epsilon(F_i, 1) = \epsilon(B_r, 1) = 1$), and define two constant matrices $c_1(g), c_2(g) \in M_{K \times \Sigma_v}$ by
\[
  c_1(g) = \bd\bigl(w_v(\sigma)\,g(\epsilon(\sigma))\bigr)_{\sigma \in \Sigma_v}, \qquad
  c_2(g) = \bd\bigl(\tilde w_v(\sigma)\,g(\epsilon(\sigma))\bigr)_{\sigma \in \Sigma_v}.
\]

\begin{lemma}[Membership of the approximating elements]
\label{lem:approx-mem}
Let $v \ge 1$ and $g \in A(W, P)$. Then both $\const(c_1(g))$ and $U_v\,\const(c_2(g))\,U_v^*$ belong to $A(W', P')$.
\end{lemma}

\begin{proof}
For $\const(c_1(g))$, we apply Lemma~\ref{lem:block-criterion} with $M_\sigma = N_\sigma = w_v(\sigma) g(\epsilon(\sigma))$. Because $(g(0), \tau_W(g(1))) \in E(P)$ and $E(P)$ is closed under scalar multiplication, conditions~(i) and~(ii) hold since $w_v(F_i, 0) = w_v(F_i, 1) = i/v$ and $w_v(B_r, 0) = w_v(B_r, 1) = r/v$. Condition~(iii) holds because $w_v(F_0, 1) = w_v(F_0, 0) = 0$, so both sides vanish. Condition~(iv) holds because $w_v(F_r, 1) = w_v(B_r, 1) = r/v$ with $\epsilon(F_r, 1) = \epsilon(B_r, 1) = 1$, and $w_v(B_r, 0) = w_v(F_r, 0) = r/v$ with $\epsilon(B_r, 0) = \epsilon(F_r, 0) = 0$.

For $y = U_v\,\const(c_2(g))\,U_v^*$, Lemma~\ref{lem:rot}(ii) and~(iv) yield $y(0) = \bd(M)$ and $y(1) = \bd(N)$, where
\[
  M_\sigma = \tilde w_v(\sigma)\,g(\epsilon(\sigma)), \qquad
  N_\sigma = M_{(\rho_2 \circ \rho_1)(\sigma)} \qquad (\sigma \in \Sigma_v).
\]
We verify the four conditions of Lemma~\ref{lem:block-criterion}. Since both $\rho_1$ and $\rho_2$ fix every $(F_i, 1)$ and every $(B_r, 0)$, we have $N_{(F_i, 1)} = M_{(F_i, 1)} = \tilde w_v(F_i, 1) g(1)$ and $N_{(B_r, 0)} = M_{(B_r, 0)} = \tilde w_v(B_r, 0) g(0)$. Because $\tilde w_v(F_i, 0) = \tilde w_v(F_i, 1)$ and $\tilde w_v(B_r, 0) = \tilde w_v(B_r, 1)$, scaling $(g(0), \tau_W(g(1))) \in E(P)$ establishes~(i) and~(ii). For~(iii), $\rho_2(\rho_1(F_0, 0)) = \rho_2(F_0, 0) = (B_1, 1)$, so
\[
  N_{(F_0, 0)} = M_{(B_1, 1)} = \tilde w_v(B_1, 1)\,g(1) = 1 \cdot g(1) = \tilde w_v(F_0, 1)\,g(1) = M_{(F_0, 1)}.
\]
For the first half of~(iv), fix $1 \le r \le v$. We have $\rho_1(B_r, 1) = (F_r, 0)$. If $r = v$, then $\rho_2(F_v, 0) = (F_v, 0)$, so $N_{(B_v, 1)} = \tilde w_v(F_v, 0) g(0) = (1 - v/v) g(0) = 0 = (1 - v/v) g(1) = M_{(F_v, 1)}$. If $1 \le r < v$, then $\rho_2(F_r, 0) = (B_{r+1}, 1)$, so
\[
  N_{(B_r, 1)} = M_{(B_{r+1}, 1)} = \left(1 - \frac{r}{v}\right) g(1) = \tilde w_v(F_r, 1)\,g(1) = M_{(F_r, 1)}.
\]
For the second half of~(iv), $\rho_2(\rho_1(F_r, 0)) = \rho_2(B_r, 1) = (F_{r-1}, 0)$ for every $1 \le r \le v$, whence
\[
  N_{(F_r, 0)} = M_{(F_{r-1}, 0)} = \left(1 - \frac{r - 1}{v}\right) g(0) = \tilde w_v(B_r, 0)\,g(0) = M_{(B_r, 0)}.
\]
By Lemma~\ref{lem:block-criterion}, $y \in A(W', P')$.
\end{proof}

\begin{theorem}[One-step approximate decomposition]
\label{thm:one-step}
Let $v \ge 1$, $g \in C(I, M_K)$, $\delta \ge 0$, and $R \ge 0$. Suppose that $\|g(0)\| \le R$ and $\|g(s) - g(t)\| \le \delta$ for all $s, t \in I$. Then:
\begin{align}
  \label{eq:first-approx}
  \bigl\|h_v\,\Phi_v(g) - \const(c_1(g))\bigr\| &\le \delta,\\
  \label{eq:second-approx}
  \bigl\|(1 - h_v)\,\Phi_v(g) - U_v\,\const(c_2(g))\,U_v^*\bigr\| &\le 2\delta + \frac{R}{v}.
\end{align}
\end{theorem}

\begin{proof}
For~\eqref{eq:first-approx}, evaluate at an arbitrary $s \in I$:
\[
  \bigl(h_v\,\Phi_v(g) - \const(c_1(g))\bigr)(s) = \bd\Bigl(w_v(\sigma)\bigl(g(\gamma_\sigma(s)) - g(\epsilon(\sigma))\bigr)\Bigr)_{\sigma \in \Sigma_v}.
\]
Because $0 \le w_v(\sigma) \le 1$ and $\|g(\gamma_\sigma(s)) - g(\epsilon(\sigma))\| \le \delta$, contractivity of $\bd$ yields $\|h_v \Phi_v(g)(s) - c_1(g)\| \le \delta$ for every $s \in I$.

For~\eqref{eq:second-approx}, fix $s \in I$ and abbreviate $r_1 = R_{\rho_1}(s)$ and $r_2 = R_{\rho_2}(s)$, which are unitary matrices by Lemma~\ref{lem:rot}(i), so conjugation by $r_1$ or $r_2$ is contractive. Introduce the constant block-diagonal matrices
\[
  A = \bd\bigl(\tilde w_v(\sigma)\,g(0)\bigr)_{\sigma \in \Sigma_v}, \qquad
  T = \bd\bigl((1 - w_v(\sigma))\,g(0)\bigr)_{\sigma \in \Sigma_v}.
\]
Because $\tilde w_v \circ \rho_2 = \tilde w_v$ and $w_v \circ \rho_1 = w_v$ by~\eqref{eq:weights}, Lemma~\ref{lem:rot}(iii) gives
\[
  r_2 A r_2^* = A \qquad \text{and} \qquad r_1 T r_1^* = T.
\]
Using these two invariance identities, we expand the error at $s$ into three telescoping terms:
\begin{align*}
  \bigl((1 - h_v)\Phi_v(g)\bigr)(s) - r_1 r_2\, c_2(g)\, r_2^* r_1^*
  &= \Bigl(\bigl((1 - h_v)\Phi_v(g)\bigr)(s) - T\Bigr) - r_1(A - T)r_1^* \\
  &\quad - r_1\bigl(r_2(c_2(g) - A)r_2^*\bigr)r_1^*.
\end{align*}
We bound each term in operator norm via contractivity of $\bd$ and unitary conjugation:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em,itemsep=2pt]
  \item $\bigl((1 - h_v)\Phi_v(g)\bigr)(s) - T = \bd\bigl((1 - w_v(\sigma))(g(\gamma_\sigma(s)) - g(0))\bigr)_{\sigma \in \Sigma_v}$, whose norm is at most $\delta$ since $0 \le 1 - w_v(\sigma) \le 1$.
  \item $A - T = \bd\bigl((\tilde w_v(\sigma) - (1 - w_v(\sigma)))g(0)\bigr)_{\sigma \in \Sigma_v}$, whose norm is at most $R/v$ by~\eqref{eq:weights} and $\|g(0)\| \le R$. Hence $\|r_1(A - T)r_1^*\| \le R/v$.
  \item $c_2(g) - A = \bd\bigl(\tilde w_v(\sigma)(g(\epsilon(\sigma)) - g(0))\bigr)_{\sigma \in \Sigma_v}$, whose norm is at most $\delta$ since $0 \le \tilde w_v(\sigma) \le 1$. Hence $\|r_1 r_2(c_2(g) - A)r_2^* r_1^*\| \le \delta$.
\end{enumerate}
Summing the three bounds gives~\eqref{eq:second-approx}.
\end{proof}

\section{Towers of Eventually Coherent Sequences}
\label{sec:limit}

We package the inductive construction into an abstract $C^*$-algebraic tower so that separability and weak complexity rank at most one follow transparently from one-step decomposability.

\begin{definition}[Tower and limit algebra]
\label{def:tower}
A \emph{tower} $\Tcal = (B_n, E_n, A_n, \varphi_n, \ev_n)_{n \ge 0}$ consists of:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item unital $C^*$-algebras $B_n$ and nontrivial finite-dimensional unital $C^*$-algebras $E_n$;
  \item unital $*$-subalgebras $A_n \subseteq B_n$;
  \item unital $*$-homomorphisms $\varphi_n : B_n \to B_{n+1}$ satisfying $\varphi_n(A_n) \subseteq A_{n+1}$;
  \item unital $*$-homomorphisms $\ev_n : B_n \to E_n$.
\end{itemize}
Let $\Pcal = \ell^\infty(\N, (E_n)_{n \ge 0})$ be the bounded product $C^*$-algebra of sequences $x = (x_n)_{n \ge 0}$ with $x_n \in E_n$ and $\|x\| = \sup_{n \ge 0} \|x_n\| < \infty$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
  \item A sequence $G = (G_m)_{m \ge 0}$ with $G_m \in B_m$ is \emph{coherent from stage $N$} if $G_m \in A_m$ and $G_{m+1} = \varphi_m(G_m)$ for all $m \ge N$.
  \item Let $\Acal_0 \subseteq \Pcal$ be the unital $*$-subalgebra of \emph{eventually coherent sequences}: those $x \in \Pcal$ for which there exist $N \in \N$ and a sequence $G$ coherent from $N$ such that $x_m = \ev_m(G_m)$ for all $m \ge N$.
  \item The \emph{limit algebra} of $\Tcal$ is the norm closure $\Acal = \overline{\Acal_0} \subseteq \Pcal$, which is a unital $C^*$-subalgebra of $\Pcal$.
\end{enumerate}
\end{definition}

Note that if $G$ is coherent from stage $N$, then contractivity of the $*$-homomorphisms $\varphi_m$ yields $\|G_m\| \le \|G_N\|$ for all $m \ge N$, and hence $\|\ev_m(G_m)\| \le \|G_N\|$ for all $m \ge N$. Consequently:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item (\emph{Norm bound}) If $z \in \Pcal$ agrees with $\ev_m(G_m)$ for all $m \ge N$, $\|G_N\| \le \delta$, and $\|z_m\| \le \delta$ for all $m < N$ ($\delta \ge 0$), then $\|z\| \le \delta$.
  \item (\emph{Lifting with prescribed prefix}) Given any $N \in \N$, any $y \in A_N$, and any $f \in \prod_{m \ge 0} E_m$, defining $G_m = (\varphi_{m-1} \circ \dots \circ \varphi_N)(y)$ for $m \ge N$ (and $G_m = 0$ for $m < N$) and $x_m = \ev_m(G_m)$ for $m \ge N$ (and $x_m = f_m$ for $m < N$) produces a bounded sequence $x \in \Acal_0 \subseteq \Acal$ with $G$ coherent from $N$, $G_N = y$, $x_m = f_m$ for $m < N$, and $x_m = \ev_m(G_m)$ for $m \ge N$.
\end{itemize}

For $N \in \N$ and a unital $*$-subalgebra $C \subseteq B_N$, define the \emph{tail subalgebra}
\[
  \Acal(N, C) = \bigl\{x \in \Pcal : \exists\, G \text{ coherent from } N \text{ with } G_N \in C \text{ and } x_m = \ev_m(G_m)\;\forall m \ge N\bigr\}.
\]
Clearly $\Acal(N, C)$ is a unital $*$-subalgebra of $\Acal_0 \subseteq \Acal$.

\begin{lemma}[Finite-dimensionality of tail subalgebras]
\label{lem:fd-tail}
If $\ev_N|_C$ is injective (that is, $c \in C$ and $\ev_N(c) = 0$ imply $c = 0$), then $\Acal(N, C)$ is a finite-dimensional unital $C^*$-subalgebra of $\Acal$.
\end{lemma}

\begin{proof}
Consider the $\C$-linear map $L : \Acal(N, C) \to \prod_{m=0}^{N} E_m$ given by $L(x) = (x_0, \dots, x_N)$. The codomain is finite-dimensional because each $E_m$ is finite-dimensional. If $L(x) = 0$ and $G$ is a witnessing sequence coherent from $N$ with $G_N \in C$, then $\ev_N(G_N) = x_N = 0$, so $G_N = 0$ by injectivity of $\ev_N|_C$. Since also $x_m = 0$ for all $m < N$, the norm bound gives $\|x\| \le 0$, so $x = 0$. Thus $L$ is injective, whence $\Acal(N, C)$ is finite-dimensional (and hence automatically closed in $\Acal$).
\end{proof}

\begin{proposition}[Separability of the limit]
\label{prop:separable}
If each ambient $C^*$-algebra $B_n$ is second-countable, then the limit $C^*$-algebra $\Acal$ is separable.
\end{proposition}

\begin{proof}
For each $N \in \N$, endow the product $Q_N = \bigl(\prod_{m < N} E_m\bigr) \times A_N$ with the maximum metric. Choosing the canonical lift $\Lambda_N : Q_N \to \Pcal$ sending $((f_0,\dots,f_{N-1}), y)$ to the element $x \in \Acal_0$ with prefix $(f_0,\dots,f_{N-1})$ and coherent tail starting at $G_N = y$, the norm bound shows that $\|\Lambda_N(p) - \Lambda_N(q)\| \le d(p, q)$ for all $p, q \in Q_N$, so $\Lambda_N$ is $1$-Lipschitz and hence continuous. Each $E_m$ is finite-dimensional and hence second-countable, and $A_N \subseteq B_N$ is second-countable, so $Q_N$ is separable. Because every $x \in \Acal_0$ belongs to $\Lambda_N(Q_N)$ for some $N$, we have $\Acal_0 \subseteq \bigcup_{N=0}^{\infty} \Lambda_N(Q_N)$, a countable union of separable sets. Hence $\Acal_0$ and its closure $\Acal$ are separable.
\end{proof}

\begin{definition}[Decomposable tower]
\label{def:decomposable}
A tower $\Tcal$ is \emph{decomposable} if for every $N_0 \in \N$, every finite family $(G^{(i)})_{i \in \iota}$ of sequences coherent from stage $N_0$, and every $\varepsilon > 0$, there exist $N \ge N_0$, an element $k \in A_N$ with $\|k\| \le 1$, and unital $*$-subalgebras $C, D \subseteq A_N$ on which $\ev_N$ is injective such that, writing $H_N = k^* k \in A_N$, every $i \in \iota$ satisfies:
\[
  H_N G_N^{(i)} = G_N^{(i)} H_N, \qquad
  \exists\, c \in C,\; \|H_N G_N^{(i)} - c\| \le \varepsilon, \qquad
  \exists\, d \in D,\; \|(1 - H_N) G_N^{(i)} - d\| \le \varepsilon.
\]
\end{definition}

\begin{theorem}[Weak complexity rank of a decomposable tower]
\label{thm:tower-wcr}
If a tower $\Tcal$ is decomposable, then its limit algebra $\Acal$ has weak complexity rank at most one.
\end{theorem}

\begin{proof}
Let $X \subseteq \Acal$ be a finite subset and let $\varepsilon > 0$. By density of $\Acal_0$ in $\Acal$, for each $x \in X$ choose $y_x \in \Acal_0$, an integer $n_x \in \N$, and a sequence $G^{(x)}$ coherent from $n_x$ such that $(y_x)_m = \ev_m(G_m^{(x)})$ for all $m \ge n_x$ and $\|x - y_x\| < \varepsilon/4$. Set $N_0 = \max_{x \in X} n_x$ (or $N_0 = 0$ if $X = \emptyset$); then every $G^{(x)}$ is coherent from $N_0$.

Apply Definition~\ref{def:decomposable} to $(G^{(x)})_{x \in X}$ at stage $N_0$ with tolerance $\varepsilon/4$ to obtain $N \ge N_0$, $k \in A_N$ with $\|k\| \le 1$, and unital $*$-subalgebras $C, D \subseteq A_N$ on which $\ev_N$ is injective. Lift $k$ with zero prefix to obtain $\kappa \in \Acal_0 \subseteq \Acal$ and a sequence $G^\kappa$ coherent from $N$ with $G_N^\kappa = k$, $\kappa_m = 0$ for $m < N$, and $\kappa_m = \ev_m(G_m^\kappa)$ for $m \ge N$. By the norm bound, $\|\kappa\| \le \|k\| \le 1$. Set $h = \kappa^* \kappa \in \Acal$; then $h$ is a positive contraction ($\|h\| = \|\kappa\|^2 \le 1$) with $h_m = 0$ for $m < N$ and $h_m = \ev_m((G^\kappa)_m^* G_m^\kappa)$ for $m \ge N$.

By Lemma~\ref{lem:fd-tail}, the tail subalgebras $\Acal(N, C)$ and $\Acal(N, D)$ are finite-dimensional unital $C^*$-subalgebras of $\Acal$. Fix $x \in X$; by Definition~\ref{def:decomposable}, $H_N = k^* k \in A_N$ commutes with $G_N^{(x)}$, and there exist $c \in C$ and $d \in D$ with $\|H_N G_N^{(x)} - c\| \le \varepsilon/4$ and $\|(1 - H_N) G_N^{(x)} - d\| \le \varepsilon/4$. We verify the three estimates of Definition~\ref{def:wcr}:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Commutator.} For $m < N$, $h_m = 0$ so $(h y_x - y_x h)_m = 0$. For $m \ge N$, $h y_x - y_x h$ has coherent tail $(G^\kappa)^* G^\kappa G^{(x)} - G^{(x)} (G^\kappa)^* G^\kappa$, which vanishes at stage $N$ because $H_N G_N^{(x)} = G_N^{(x)} H_N$. By the norm bound, $h y_x = y_x h$. Therefore
  \[
    \|hx - xh\| = \|h(x - y_x) - (x - y_x)h\| \le 2\|h\|\|x - y_x\| < 2 \cdot \frac{\varepsilon}{4} < \varepsilon.
  \]
  \item \emph{Approximation in $\Acal(N, C)$.} Lift $c \in C \subseteq A_N$ with zero prefix to obtain $z_1 \in \Acal(N, C)$ with $(z_1)_m = 0$ for $m < N$ and coherent tail $G^{(1)}$ starting at $G_N^{(1)} = c$. For $m < N$, $(h y_x - z_1)_m = 0$; at stage $N$, $\|H_N G_N^{(x)} - c\| \le \varepsilon/4$. Hence $\|h y_x - z_1\| \le \varepsilon/4$ by the norm bound, and thus
  \[
    \|hx - z_1\| \le \|h(x - y_x)\| + \|h y_x - z_1\| < \frac{\varepsilon}{4} + \frac{\varepsilon}{4} < \varepsilon.
  \]
  \item \emph{Approximation in $\Acal(N, D)$.} Lift $d \in D \subseteq A_N$ with prefix agreeing with $y_x$ on all $m < N$ to obtain $z_2 \in \Acal(N, D)$ with $(z_2)_m = (y_x)_m$ for $m < N$ and coherent tail $G^{(2)}$ starting at $G_N^{(2)} = d$. For $m < N$, $((1 - h)y_x - z_2)_m = (1 - 0)(y_x)_m - (y_x)_m = 0$; at stage $N$, $\|(1 - H_N) G_N^{(x)} - d\| \le \varepsilon/4$. Hence $\|(1 - h)y_x - z_2\| \le \varepsilon/4$ by the norm bound, and therefore
  \begin{align*}
    \|(1 - h)x - z_2\|
    &\le \|(x - y_x) - h(x - y_x)\| + \|(1 - h)y_x - z_2\| \\
    &\le 2\|x - y_x\| + \frac{\varepsilon}{4} < \frac{3\varepsilon}{4} < \varepsilon. \qedhere
  \end{align*}
\end{enumerate}
\end{proof}

\section{Proof of the Main Theorem}
\label{sec:main-proof}

We now instantiate the tower of Section~\ref{sec:limit} with the matched-end interval algebras of Section~\ref{sec:intervals}. Define a sequence of finite sets $K_n$ (all nonempty), permutations $W_n \in \operatorname{Sym}(K_n)$, and subsets $P_n \subseteq K_n$ recursively by
\[
  (K_0, W_0, P_0) = (\{*\},\, \id_{\{*\}},\, \{*\}), \qquad
  (K_{n+1}, W_{n+1}, P_{n+1}) = (K_n \times \Sigma_{n+1},\, W_n',\, P_n'),
\]
where $(W_n', P_n')$ is the next-stage permutation and end block of Section~\ref{sec:intervals} with multiplicity $v = n + 1$. Define the tower $\Tcal$ by
\[
  B_n = C(I, M_{K_n}), \quad
  E_n = M_{K_n} \oplus M_{K_n}, \quad
  A_n = A(W_n, P_n), \quad
  \varphi_n = \Phi_{n+1}, \quad
  \ev_n = \ev_{W_n}.
\]
By Proposition~\ref{prop:connect}(i), $\varphi_n(A_n) \subseteq A_{n+1}$, and because $K_n$ is finite and nonempty, each $E_n$ is nontrivial and finite-dimensional. Let $\Acal = \overline{\Acal_0} \subseteq \Pcal = \ell^\infty(\N, (E_n)_n)$ be the limit $C^*$-algebra of $\Tcal$.

\begin{lemma}[Vanishing oscillation of coherent sequences]
\label{lem:osc-vanish}
Let $G$ be a sequence coherent from stage $N$ in $\Tcal$, and let $\delta > 0$. Then there exists $M \ge N$ such that $\|G_m(s) - G_m(t)\| \le \delta$ for all $m \ge M$ and all $s, t \in I$.
\end{lemma}

\begin{proof}
Since $I = [0,1]$ is compact, $G_N \in C(I, M_{K_N})$ is uniformly continuous: there exists $\eta > 0$ such that $\|G_N(s) - G_N(t)\| < \delta$ whenever $|s - t| < \eta$, and in particular $\|G_N(s) - G_N(t)\| \le \delta$ whenever $|s - t| \le \eta/2$. By induction on $j \ge 0$ using $G_{N+j+1} = \Phi_{N+j+1}(G_{N+j})$ and Proposition~\ref{prop:connect}(ii), we obtain
\[
  \|G_{N+j}(s) - G_{N+j}(t)\| \le \delta \qquad \text{whenever } |s - t| \le 2^j \cdot \frac{\eta}{2}.
\]
Choose $j \in \N$ with $2^j > 2/\eta$ and set $M = N + j$. For every $m = N + i \ge M$ and every $s, t \in I$, we have $|s - t| \le 1 < 2^j(\eta/2) \le 2^i(\eta/2)$, whence $\|G_m(s) - G_m(t)\| \le \delta$.
\end{proof}

To supply the subalgebras $C$ and $D$ in Definition~\ref{def:decomposable}, note that for any unitary path $U \in C(I, M_K)$ ($U^* U = U U^* = 1$) and any unital $*$-subalgebra $A \subseteq C(I, M_K)$, the set
\[
  \mathcal{C}(A, U) = \bigl\{y \in A : \exists\, c \in M_K,\; y = U\,\const(c)\,U^*\bigr\}
\]
is a unital $*$-subalgebra of $A$. Moreover, if $U(0) = 1_K$, then $\ev_W|_{\mathcal{C}(A, U)}$ is injective: if $y = U\,\const(c)\,U^*$ satisfies $\ev_W(y) = (0, 0)$, then $c = U(0) c U(0)^* = y(0) = 0$, hence $y = 0$.

\begin{proposition}[Decomposability of the interval tower]
\label{prop:tower-decomp}
The tower $\Tcal$ is decomposable.
\end{proposition}

\begin{proof}
Let $N_0 \in \N$, let $(G^{(i)})_{i \in \iota}$ be a finite family of sequences coherent from stage $N_0$, and let $\varepsilon > 0$. By Lemma~\ref{lem:osc-vanish}, for each $i \in \iota$ choose $M_i \ge N_0$ such that $\|G_m^{(i)}(s) - G_m^{(i)}(t)\| \le \varepsilon/4$ for all $m \ge M_i$ and $s, t \in I$. Since $\iota$ is finite, choose $M_0 \in \N$ with $M_i \le M_0$ for all $i \in \iota$, choose $R \in \R$ with $\|G_{N_0}^{(i)}\| \le R$ for all $i \in \iota$, and choose $j \in \N$ with $j > 2R/\varepsilon$. Set $m = \max(N_0, M_0, j)$ and $N = m + 1 \ge N_0$, so the connecting map from stage $m$ to stage $N$ has multiplicity $v = m + 1 \ge 1$.

If $\iota$ is nonempty, then $R \ge 0$ and $m + 1 > j > 2R/\varepsilon$, whence $|R|/(m + 1) \le \varepsilon/2$. Set $k = \operatorname{sc}(\sqrt{w_{m+1}}) \in A_{m+1}$ (Lemma~\ref{lem:scalar-mem}), so $\|k\| \le 1$ and $H_N = k^* k = \operatorname{sc}(w_{m+1}) = h_{m+1}$, and take the unital $*$-subalgebras
\[
  C = \mathcal{C}(A_{m+1}, 1) \subseteq A_{m+1}, \qquad
  D = \mathcal{C}(A_{m+1}, U_{m+1}) \subseteq A_{m+1},
\]
where $1$ denotes the constant identity path in $B_{m+1}$. Because both the constant identity path $1$ and the unitary path $U_{m+1}$ evaluate to the identity matrix at $0$, the evaluation $\ev_{W_{m+1}}$ is injective on both $C$ and $D$. For each $i \in \iota$, we have $g_i := G_m^{(i)} \in A_m$, $G_{m+1}^{(i)} = \Phi_{m+1}(g_i)$, $\|g_i(0)\| \le \|g_i\| \le \|G_{N_0}^{(i)}\| \le |R|$, and $\|g_i(s) - g_i(t)\| \le \varepsilon/4$ for all $s, t \in I$. Thus:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item $H_N G_N^{(i)} = h_{m+1}\Phi_{m+1}(g_i) = \Phi_{m+1}(g_i) h_{m+1} = G_N^{(i)} H_N$;
  \item $\const(c_1(g_i)) \in C$ by Lemma~\ref{lem:approx-mem}, and $\|H_N G_N^{(i)} - \const(c_1(g_i))\| \le \varepsilon/4 \le \varepsilon$ by Theorem~\ref{thm:one-step};
  \item $U_{m+1}\,\const(c_2(g_i))\,U_{m+1}^* \in D$ by Lemma~\ref{lem:approx-mem}, and
  \[
    \bigl\|(1 - H_N) G_N^{(i)} - U_{m+1}\,\const(c_2(g_i))\,U_{m+1}^*\bigr\| \le 2 \cdot \frac{\varepsilon}{4} + \frac{|R|}{m + 1} \le \frac{\varepsilon}{2} + \frac{\varepsilon}{2} = \varepsilon
  \]
  by Theorem~\ref{thm:one-step}.
\end{itemize}
Hence $\Tcal$ is decomposable.
\end{proof}

\begin{theorem}[Failure of real rank zero]
\label{thm:not-rrz}
The limit $C^*$-algebra $\Acal$ does not have real rank zero.
\end{theorem}

\begin{proof}
Consider the coordinate path $a_0 \in B_0 = C(I, M_{\{*\}})$ defined by $a_0(t) = (2t - 1)\, 1_{K_0}$. Since $P_0 = \{*\}$, we have $p_{P_0} = 1_{K_0}$, so $a_0 \in A_0$ is self-adjoint with $a_0(0) = -1_{K_0}$, $a_0(1) = 1_{K_0}$, and $\chi_{P_0}(a_0(0))\chi_{P_0}(\tau_{W_0}(a_0(1))) = (-1)(1) = -1$; thus $a_0$ satisfies the opposite-ends condition (Definition~\ref{def:opposite-ends}) for $(W_0, P_0)$.

Lift $a_0$ from stage $0$ to obtain an element $a \in \Acal_0 \subseteq \Acal$ and a sequence $G^a$ coherent from stage $0$ with $G_0^a = a_0$ and $a_m = \ev_{W_m}(G_m^a)$ for all $m \ge 0$. By induction on $m$ using Proposition~\ref{prop:opposite-connect} and the fact that $\Phi_{m+1}$ is a $*$-homomorphism, every $G_m^a$ is self-adjoint and satisfies the opposite-ends condition for $(W_m, P_m)$. In particular, $a$ is self-adjoint in $\Acal$.

Suppose toward a contradiction that $\Acal$ has real rank zero. Applying Definition~\ref{def:rrz} to $a$ with tolerance $1/4$ yields a self-adjoint element $b \in \Acal$ with finite spectrum $\sigma_\Acal(b)$ such that $\|a - b\| < 1/4$. Because the open interval $(0, 1/4)$ is infinite and $\sigma_\Acal(b)$ is finite, there exists $r \in (0, 1/4)$ with $r \notin \sigma_\Acal(b)$. Set $c = b - r 1_\Acal \in \Acal$. Then $c$ is self-adjoint, $c$ is invertible in $\Acal$ with inverse $u \in \Acal$ ($uc = 1_\Acal$), and
\[
  \|a - c\| = \|(a - b) + r 1_\Acal\| \le \|a - b\| + r < \frac{1}{4} + \frac{1}{4} = \frac{1}{2}.
\]
Set $\delta = \bigl(4(\|u\| + 1)\bigr)^{-1}$. Then $0 < \delta \le 1/4$ and $2\|u\|\delta < 1$. By density of $\Acal_0$ in $\Acal$, choose $y \in \Acal_0$, an integer $N \in \N$, and a sequence $G$ coherent from $N$ such that $y_m = \ev_{W_m}(G_m)$ for all $m \ge N$ and $\|c - y\| < \delta$. Symmetrize by setting
\[
  y' = \frac{1}{2}(y + y^*), \qquad G'_m = \frac{1}{2}(G_m + G_m^*).
\]
Then $G'$ is coherent from $N$, $y'_m = \ev_{W_m}(G'_m)$ for all $m \ge N$, each $G'_m$ is self-adjoint, and since $c^* = c$,
\[
  \|c - y'\| = \frac{1}{2}\bigl\|(c - y) + (c - y)^*\bigr\| \le \|c - y\| < \delta.
\]
By Lemma~\ref{lem:osc-vanish}, choose $M \ge N$ such that the path $g := G'_M \in A_M$ satisfies $\|g(s) - g(t)\| \le \delta$ for all $s, t \in I$. Write $a_M^{\mathrm{path}} := G_M^a \in A_M$.

First, we check endpoint proximity. Because $\|y' - a\| \le \|y' - c\| + \|c - a\| < \delta + 1/2 \le 3/4 < 1$, projecting onto the $M$-th coordinate $E_M = M_{K_M} \oplus M_{K_M}$ gives
\[
  \max\bigl(\|g(0) - a_M^{\mathrm{path}}(0)\|,\, \|\tau_{W_M}(g(1)) - \tau_{W_M}(a_M^{\mathrm{path}}(1))\|\bigr) = \|y'_M - a_M\| \le \|y' - a\| < 1.
\]
Second, we show that $g(s)$ is invertible for every $s \in I$. Write $u_M, c_M \in M_{K_M}$ for the first components of $u_M^{\mathrm{end}}, c_M^{\mathrm{end}} \in E_M = M_{K_M} \oplus M_{K_M}$ (the $M$-th coordinates of $u, c \in \Acal \subseteq \Pcal$). Since $uc = 1_\Acal$, we have $u_M c_M = 1_{K_M}$ and $\|u_M\| \le \|u\|$. Moreover, $\|c_M - g(0)\| \le \|c_M^{\mathrm{end}} - y'_M\| \le \|c - y'\| < \delta$, and $\|g(0) - g(s)\| \le \delta$ for all $s \in I$, so $\|c_M - g(s)\| \le 2\delta$. Consequently,
\[
  \|u_M(c_M - g(s))\| \le \|u_M\|\|c_M - g(s)\| \le 2\|u\|\delta < 1.
\]
Therefore $u_M g(s) = 1_{K_M} - u_M(c_M - g(s))$ is invertible in $M_{K_M}$, whence $\det(u_M)\det(g(s)) = \det(u_M g(s)) \neq 0$, so $g(s)$ is invertible for every $s \in I$.

Applying Theorem~\ref{thm:obstruction} to the self-adjoint paths $a_M^{\mathrm{path}}, g \in A(W_M, P_M)$ yields a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Because each $M_{K_n}$ is finite-dimensional (hence second-countable) and $I = [0,1]$ is compact metrizable, every ambient algebra $B_n = C(I, M_{K_n})$ is second-countable. Thus $\Acal$ is a separable unital $C^*$-algebra by Proposition~\ref{prop:separable}. By Proposition~\ref{prop:tower-decomp} and Theorem~\ref{thm:tower-wcr}, $\Acal$ has weak complexity rank at most one. By Theorem~\ref{thm:not-rrz}, $\Acal$ does not have real rank zero.
\end{proof}

\section{Formal Verification in Lean~4}
\label{sec:formalization}

The main theorem (Theorem~\ref{thm:main}) and every numbered definition, lemma, proposition, and theorem in Sections~\ref{sec:intervals}--\ref{sec:main-proof} required for its proof are machine-checked in Lean~4 (\code{leanprover/lean4:v4.35.0}) against Mathlib \texttt{v4.35.0}. The formalization resides in the self-contained package \code{TruthMines/WeakComplexityRankRealRank} (6 modules, 1,850 lines total) at the pinned repository snapshot
\begin{center}
  \small\url{https://github.com/tomato414941/truth-mines/tree/88875b2b997f7febbac8cdff872bd9d97123bb6b/TruthMines/WeakComplexityRankRealRank}
\end{center}
with the following pinned identifiers:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item Repository commit SHA: \code{88875b2b997f7febbac8cdff872bd9d97123bb6b}
  \item Directory tree SHA: \code{0a4562ff148e7375d1957d5f9d9cbab7e1f3954b}
  \item Mathlib \texttt{v4.35.0} revision: \code{56a005855ea17e0b0958f73ec801ae140b0a1679}
\end{itemize}

\paragraph{Dependencies and exact formal scope.}
The package \code{TruthMines/WeakComplexityRankRealRank} has no internal dependencies on other packages in the repository; it depends solely on Mathlib. Its main exported theorem \lean{exists_weakComplexityRankLEOne_not_realRankZero} directly formalizes Theorem~\ref{thm:main} as the existence of a type \texttt{A : Type} equipped with a Mathlib \texttt{CStarAlgebra A} instance (which is unital over $\C$), a \texttt{TopologicalSpace.SeparableSpace A} instance, \lean{WeakComplexityRankLEOne}~\texttt{A}, and $\neg$\,\lean{RealRankZero}~\texttt{A}. Note two minor index conventions in the Lean formalization: backward slots are indexed by \texttt{Fin v} (with $j \in \{0, \dots, v-1\}$ corresponding to $r = j + 1 \in \{1, \dots, v\}$ in the text), and $P \subseteq K$ is represented by its Boolean indicator \texttt{P : K $\to$ Bool}. Expository observations in the prose (such as the isometry parenthetical for $\bd$, the slot count $4v+2$, and the cycle decomposition of $\pi_v$) and the literature-dependent consequences in Remark~\ref{rem:consequences} (non-simplicity, nuclear dimension equal to one, weak complexity rank strictly equal to one, and failure of complexity rank at most one) lie outside this formalization.

\paragraph{Axiom and kernel audit.}
All 6 modules compile cleanly with \texttt{lake build} \code{TruthMines.WeakComplexityRankRealRank.Main} and pass the repository's compiled-artifact verifier (\texttt{python3} \code{tools/verify_lean.py} \texttt{-\/-compiled -\/-require-compiled} on all 6 module files) with zero \code{sorry}, zero \code{admit}, zero custom axioms, zero \code{native_decide}, and zero external proof certificates. Running \texttt{\#print axioms} on \lean{exists_weakComplexityRankLEOne_not_realRankZero} and all principal intermediate theorems confirms that the formalization depends solely on Lean's three standard axioms: \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.

\paragraph{Reproducing the verification.}
Starting from a checkout of commit \nolinkurl{88875b2b997f7febbac8cdff872bd9d97123bb6b} with Lean \texttt{v4.35.0} installed, run:
\begin{verbatim}
lake build TruthMines.WeakComplexityRankRealRank.Main
python3 tools/verify_lean.py --compiled --require-compiled \
  TruthMines/WeakComplexityRankRealRank/*.lean
\end{verbatim}

Table~\ref{tab:correspondence} records the correspondence between the definitions and results in this paper and the principal machine-checked declarations across all 6 Lean modules (all under the namespace \code{TruthMines.WeakComplexityRankRealRank}).

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.21\textwidth} >{\raggedright\arraybackslash}p{0.22\textwidth} >{\raggedright\arraybackslash}p{0.51\textwidth}}
\caption{Correspondence between paper results and principal verified Lean~4 declarations (6 modules, 1,850 lines).}
\label{tab:correspondence}\\
\toprule
\textbf{Paper result} & \textbf{Module (lines)} & \textbf{Principal Lean~4 declarations} \\
\midrule
\endfirsthead
\toprule
\textbf{Paper result} & \textbf{Module (lines)} & \textbf{Principal Lean~4 declarations} \\
\midrule
\endhead
\midrule
\multicolumn{3}{r}{\emph{Continued on next page}}\\
\endfoot
\bottomrule
\endlastfoot
Def.~\ref{def:wcr}, Def.~\ref{def:rrz} & \lean{Basic.lean} (35) & \lean{WeakComplexityRankLEOne}, \lean{RealRankZero} \\
Def.~\ref{def:interval-algebra}, Lem.~\ref{lem:swap-end}, Lem.~\ref{lem:block-criterion}, Prop.~\ref{prop:connect} & \lean{Interval.lean} (372) & \lean{pr}, \lean{tw}, \lean{bd}, \lean{endAlgebra}, \lean{ends}, \lean{intervalAlgebra}, \lean{Slot}, \lean{slotPerm}, \lean{slotTwist}, \lean{slotSet}, \lean{nextPerm}, \lean{nextSet}, \lean{slotPath}, \lean{connect}, \lean{swap_mem_endAlgebra}, \lean{mem_intervalAlgebra_next}, \lean{connect_mem}, \lean{connect_osc} \\
Lem.~\ref{lem:det-path}, Lem.~\ref{lem:chi-pos}, Def.~\ref{def:opposite-ends}, Prop.~\ref{prop:opposite-connect}, Thm.~\ref{thm:obstruction} & \lean{Sign.lean} (213) & \lean{chi}, \lean{det_eq_chi_mul}, \lean{det_mul_det_pos}, \lean{chi_mul_chi_pos}, \lean{OppositeEnds}, \lean{OppositeEnds.connect}, \lean{OppositeEnds.not_close} \\
Lem.~\ref{lem:rot}, Lem.~\ref{lem:scalar-mem}, Lem.~\ref{lem:approx-mem}, Thm.~\ref{thm:one-step} & \lean{Decomposition.lean} (460) & \lean{slotMatrix}, \lean{rot}, \lean{rot_mul_star}, \lean{rot_mul_bd}, \lean{rot_one_conj}, \lean{swapSucc}, \lean{swapCast}, \lean{weight}, \lean{coweight}, \lean{scalarPath}, \lean{scalarPath_mem}, \lean{conjPath}, \lean{firstConst}, \lean{secondConst}, \lean{firstConst_mem}, \lean{secondConst_mem}, \lean{norm_sub_firstConst_le}, \lean{norm_sub_secondConst_le} \\
Def.~\ref{def:tower}, Lem.~\ref{lem:fd-tail}, Prop.~\ref{prop:separable}, Def.~\ref{def:decomposable}, Thm.~\ref{thm:tower-wcr} & \lean{Limit.lean} (389) & \lean{Tower}, \lean{Tower.Prod}, \lean{Tower.Coherent}, \lean{Tower.exists_lift}, \lean{Tower.tailAlgebra}, \lean{Tower.eventual}, \lean{Tower.limit}, \lean{Tower.finiteDimensional_tail}, \lean{Tower.Decomposable}, \lean{Tower.weakComplexityRankLEOne}, \lean{Tower.separableSpace_limit} \\
Lem.~\ref{lem:osc-vanish}, Prop.~\ref{prop:tower-decomp}, Thm.~\ref{thm:not-rrz}, Thm.~\ref{thm:main} & \lean{Main.lean} (381) & \lean{Stage}, \lean{stage}, \lean{tower}, \lean{exists_osc_le}, \lean{conjAlgebra}, \lean{eq_zero_of_ends_eq_zero}, \lean{decomposable_tower}, \lean{coordinate}, \lean{not_realRankZero_limit}, \lean{exists_weakComplexityRankLEOne_not_realRankZero} \\
\end{longtable}
\end{center}

\clearpage
\bibliographystyle{plain}
\bibliography{references}

\end{document}